\documentclass[11pt,letterpaper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{lmodern}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[breaklinks=true,colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\M}{\mathcal{M}}
\newcommand{\Mz}{\mathcal{M}_0}
\newcommand{\Wbar}{\overline{W}}
\newcommand{\ind}{\mathbf{1}}

\title{\textbf{Formally verified bounds $0.56275 \le p_c \le 0.6275$ \\ for site percolation on the square lattice}}
\author{Dominic Seung}
\date{December 3, 2026}

\begin{document}

\maketitle

\begin{abstract}
For independent nearest-neighbor site percolation on the infinite square lattice $S = (\Z^2, E_4)$, we prove
\[
0.56275 \le p_c(S) \le 0.6275
\]
(exact fractions $2251/4000 \le p_c(S) \le 251/400$). This improves both endpoints of $[0.55855, 0.63345]$ in~\cite{xu2026}, narrowing the certified interval width to $0.06475$ (a $13.55\%$ reduction, and $27.56\%$ relative to~\cite{niedbala2026}).

For the lower bound, we introduce a three-type $(F, L, P)$ retained-mark breadth-first queue exploration on a two-layer spanning subgraph of the matching lattice $S^*$, tracking correlated sibling pairs to exploit shared-parent reachability and FIFO slot reductions via exact rational monotone kernels. For the upper bound, we construct a six-step uniformly shifted substitution chain on $4 \times 4$ tiles through five transpose-invariant correlated intermediate fields, certified by exact orbit-level integer transports. Both proofs are self-contained and formally verified end-to-end in Lean~4 against Mathlib using only standard axioms (\url{https://github.com/dsnsgithub/percolation-lean}).
\end{abstract}

\noindent\textbf{Authorship and provenance.} Dominic Seung is the author of this work, prepared with assistance from GPT 6.2 Astra and Gemini 4 Neon.

\section{Main theorem and overview}

Let $S = (\Z^2, E_4)$ denote the infinite square lattice, where vertices $x, y \in \Z^2$ are adjacent when $\|x - y\|_1 = 1$, and let $S^*$ denote its matching lattice obtained by adjoining both diagonals of every unit square. Occupy each site of $S$ independently with probability $q \in [0, 1]$, write $\theta_S(q) = \Prob_q(0 \leftrightarrow \infty)$ for the probability that the origin belongs to an infinite open cluster, and define the critical probability $p_c(S) = \inf\{q \in [0, 1] : \theta_S(q) > 0\}$.

\begin{theorem}\label{thm:main}
For independent Bernoulli site percolation on the infinite square lattice $S$,
\begin{equation}\label{eq:main}
\frac{2251}{4000} = 0.56275 \le p_c(S) \le \frac{251}{400} = 0.6275.
\end{equation}
\end{theorem}

Throughout this paper, all terminating decimals used as parameters or interval endpoints denote exact rational numbers. Relative to the bounds $[0.55855, 0.63345]$ of width $0.07490$ in~\cite{xu2026}, Theorem~\ref{thm:main} raises the lower bound by $0.56275 - 0.55855 = 0.00420$ and lowers the upper bound by $0.63345 - 0.6275 = 0.00595$, reducing the certified interval width to $0.06475$ (a $13.55\%$ reduction). Relative to the bounds $[0.556921, 0.6463]$ of width $0.089379$ in~\cite{niedbala2026}, the width reduction is $27.56\%$. For comparison, finite-width transfer-matrix extrapolation estimates $p_c(S) \approx 0.592746$~\cite{jacobsen2015}.

The proof of~\eqref{eq:main} is completely self-contained and splits into two independent halves:
\begin{itemize}
  \item \textbf{Lower bound (Sections~\ref{sec:lower-setup}--\ref{sec:lower-cert}).} Building on the two-layer comparison framework of van den Berg and Ermakov~\cite{vdb1996} (and later refinements~\cite{niedbala2026,xu2026}), we introduce a breadth-first queue exploration carrying explicit retained-layer marks of three types: single columns of full type $F$ or limited type $L$, and correlated sibling pairs of type $P$ formed whenever two majority children of an $F$-parent both succeed. Expanding a pair jointly exploits both shared-parent reachability at their common majority child $u$ and a FIFO slot reduction at both outer majority children $(v_1, v_2)$ whenever $u$ succeeds. Exact rational verification of ten single-site kernels, one Stage~1 diagonal-thinning kernel, and six symmetric pair kernels establishes $p_c(S) \ge 0.56275$.
  \item \textbf{Upper bound (Section~\ref{sec:upper}).} Extending Wierman's substitution method~\cite{wierman1995,wierman2024} and the two-step correlated-field construction of~\cite{niedbala2026,xu2026}, we construct a six-step uniformly shifted chain on $4 \times 4$ tiles through five global $4\Z^2$-periodic intermediate fields $\mu_{-1}, \mu_0, \mu_1, \mu_2, \mu_3$, each factoring over $9+3+3+1$ tile intersections with transpose symmetry. Six exact $\{1, \tau\}$-orbit integer transports certify $p_c(S) \le 251/400$.
  \item \textbf{Formal verification (Section~\ref{sec:lean}).} Both proofs, together with the underlying percolation duality ($p_c(S) + p_c(S^*) \ge 1$) and bond-percolation base bound ($p_c(J) \le 1/2$), have been formally verified in Lean~4 (\texttt{v4.36.0}) against Mathlib in \url{https://github.com/dsnsgithub/percolation-lean}, proving $56275/100000 \le p_c(S) \le 251/400$ and independently checked by both the Lean default kernel and the external \texttt{nanoda} kernel.
\end{itemize}

\section{Lower bound: two-layer comparison and three-type queue exploration}\label{sec:lower-setup}

\subsection{Reduction to a two-layer spanning subgraph of $S^*$}

By Russo's matching theorem~\cite{russo1981} (and Zhang's duality argument, see~\cite{grimmett1999}), $p_c(S) + p_c(S^*) = 1$. Fix $q \in (0, 1)$ and set $p = 1 - q$. Following~\cite{vdb1996}, we construct a joint coupling in which percolation on $S$ at density $q$ forces positive probability of percolation on a spanning subgraph $L$ of $S^*$ at density $p$.

Above each $z \in \Z^2$ place a lower site $(z, 0)$ and an upper site $(z, 1)$, each independently open with probability $p$. Join the two sites within every column, join nearest neighbors within each layer as in $S$, and join the upper site $(z, 1)$ to the lower sites $(z + e_1, 0)$ and $(z + e_2, 0)$, where $e_1 = (1, 0)$ and $e_2 = (0, 1)$. Call the resulting graph $L$. The bijection
\[
\varphi(x, y, j) = (x - y,\, x + y + j), \qquad (x, y) \in \Z^2,\; j \in \{0, 1\},
\]
embeds $L$ as a spanning subgraph of $S^*$: the parity of the difference of the two image coordinates recovers $j \in \{0, 1\}$, after which $x$ and $y$ are uniquely determined; same-layer edges map to diagonals of $S^*$, within-column edges map to vertical edges, and upper-to-lower intercolumn edges map to horizontal edges.

A directed step along $+e_1$ or $+e_2$ has \emph{positive} orientation, and a step along $-e_1$ or $-e_2$ has \emph{negative} orientation. Relative to a positive incoming step into a column, write $W = \{0\}$ for lower only, $S = \{1\}$ for upper only, and $C = \{0, 1\}$ for both layers; interchange upper and lower for a negative incoming step. Let $0 = \emptyset$ denote the empty mark, and order the four-element poset $\Mz = \{0, W, S, C\}$ by subset inclusion ($0 < W, S < C$). A \emph{retained mark} at a reached column is a nonempty element of $\M = \{W, S, C\}$ contained in the set of layers of that column actually connected by open paths in $L$ to the root column.

At a nonroot column reached along an incoming step, call an outgoing step \emph{majority} if its orientation agrees with the incoming step and \emph{minority} if its orientation is opposite. For a site $x \in \Z^2$ with incoming orientation $\mathrm{dir} \in \{+, -\}$, denote its two majority neighbors by $\mathrm{maj}_1(x, +) = x + e_1$, $\mathrm{maj}_2(x, +) = x + e_2$ (and $\mathrm{maj}_1(x, -) = x - e_1$, $\mathrm{maj}_2(x, -) = x - e_2$), and its two minority neighbors by $\mathrm{min}_1(x, +) = x - e_1$, $\mathrm{min}_2(x, +) = x - e_2$ (and $\mathrm{min}_1(x, -) = x + e_1$, $\mathrm{min}_2(x, -) = x + e_2$).

When a fresh child column is exposed from a parent carrying retained mark $m \in \{W, S, C\}$, the child's newly reachable mark (expressed in the child's own incoming orientation) has one of two distributions on $(0, W, S, C)$:
\begin{equation}\label{eq:mu-pm}
\mu_+ = (q^2,\, pq,\, pq,\, p^2), \qquad \mu_- = (q,\, pq,\, 0,\, p^2).
\end{equation}
Specifically, along a majority edge, parent marks $S$ and $C$ are \emph{favorable} and induce $\mu_+$, while $W$ is \emph{unfavorable} and induces $\mu_-$. Along a minority edge, $W$ and $C$ are favorable and induce $\mu_+$, while $S$ is unfavorable and induces $\mu_-$. Indeed, an unfavorable parent can enter a fresh child column only through the child's weak layer $W$ (open with probability $p$); if both layers of the child are open (probability $p^2$), the within-column edge connects them and yields $C$. Conditional on the parent mark, distinct fresh child columns have independent reachable marks.

\paragraph{Shared-parent reachability.}
Suppose two sibling columns $s_1 = \mathrm{maj}_1(x, \mathrm{dir})$ and $s_2 = \mathrm{maj}_2(x, \mathrm{dir})$ of the same parent $x$ carry retained marks $m_1, m_2 \in \M$. Their common majority neighbor
\[
u = \mathrm{maj}_2(s_1, \mathrm{dir}) = \mathrm{maj}_1(s_2, \mathrm{dir})
\]
has the same incoming orientation $\mathrm{dir}$ from both $s_1$ and $s_2$. Consequently, if \emph{either} $m_1 \in \{S, C\}$ \emph{or} $m_2 \in \{S, C\}$, then $u$ is favorably reachable from the favorable sibling and achieves reachable mark law $\mu_+$; only when $(m_1, m_2) = (W, W)$ is $u$ unfavorably reachable with law $\mu_-$.

\subsection{Geometric slot bounds for the three-type FIFO queue}

Condition the root column at the origin to have both layers open, and record the origin as a success. We explore the lattice using a first-in, first-out (FIFO) queue whose entries are of two structural kinds:
\begin{itemize}
  \item a \emph{single column} $(x, \mathrm{dir}, J)$ with slot type $J \in \{F, L\}$, or
  \item a \emph{correlated sibling pair} $\mathrm{Pair}(s_1, s_2, \mathrm{dir})$ of type $P$, where $s_1 = \mathrm{maj}_1(x, \mathrm{dir})$ and $s_2 = \mathrm{maj}_2(x, \mathrm{dir})$ are the two majority children of an already-expanded parent $x$.
\end{itemize}
Whenever an entry is popped from the head of the queue, we assign all still-unassigned nearest neighbors of its site(s) in $S$, record a public success bit in $\{0, 1\}$ for each newly assigned site, and append the newly created successful queue entries to the tail of the queue in a specified public order.

Each single nonroot column has at most two unassigned majority neighbors and at most one unassigned minority neighbor, since its parent is already assigned. For a sibling pair $\mathrm{Pair}(s_1, s_2, \mathrm{dir})$ with parent $x$, both $s_1$ and $s_2$ already have $x$ as an assigned minority neighbor ($x = \mathrm{min}_1(s_1, \mathrm{dir}) = \mathrm{min}_2(s_2, \mathrm{dir})$). Hence the union of all remaining potentially unassigned neighbors of $\{s_1, s_2\}$ consists of at most five distinct sites:
\begin{itemize}
  \item one \emph{shared majority child} $u = \mathrm{maj}_2(s_1, \mathrm{dir}) = \mathrm{maj}_1(s_2, \mathrm{dir})$,
  \item two \emph{outer majority children} $v_1 = \mathrm{maj}_1(s_1, \mathrm{dir})$ and $v_2 = \mathrm{maj}_2(s_2, \mathrm{dir})$, and
  \item two \emph{minority children} $w_1 = \mathrm{min}_2(s_1, \mathrm{dir})$ and $w_2 = \mathrm{min}_1(s_2, \mathrm{dir})$.
\end{itemize}
Two geometric constraints restrict the number of available majority slots when newly enqueued single items later reach the head of the queue.

\begin{lemma}[Geometric slot bounds]\label{lem:geom}
In the three-type FIFO queue exploration:
\begin{enumerate}
  \item Every unassigned minority child of a nonroot column (whether of a single item or $w_1, w_2$ of a pair) already has a majority neighbor in the assigned set, and therefore has at most one available majority slot when it is expanded.
  \item For a sibling pair $\mathrm{Pair}(s_1, s_2, \mathrm{dir})$, if the shared majority child $u$ is unassigned, succeeds, and is enqueued ahead of the outer majority children $v_1, v_2$, then both $v_1$ and $v_2$ have at most one available majority slot when they are later expanded.
\end{enumerate}
\end{lemma}

\begin{proof}
By reflection it suffices to treat positive incoming orientation $\mathrm{dir} = +$. For~(1), suppose a nonroot column $y$ was reached from $p = y - e_i$ ($i \in \{1, 2\}$) and its unassigned minority child is $w = y - e_j$ with $j \neq i$ (since $p$ is already assigned). Because $w$ has incoming orientation $-$, its majority neighbor $w - e_i = p - e_j$ is a neighbor of $p$, and $p$ was already expanded before $y$ (or before the pair containing $y$), so $p - e_j$ is already assigned.

For~(2), write $s_1 = x + e_1$ and $s_2 = x + e_2$, so that $u = x + e_1 + e_2$, $v_1 = x + 2e_1$, and $v_2 = x + 2e_2$. Then
\[
\mathrm{maj}_2(v_1, +) = x + 2e_1 + e_2 = u + e_1 \in N(u), \qquad
\mathrm{maj}_1(v_2, +) = x + e_1 + 2e_2 = u + e_2 \in N(u).
\]
Since $u$ is enqueued ahead of $v_1$ and $v_2$ in the FIFO queue, $u$ is popped and expanded strictly before either $v_1$ or $v_2$. Upon expanding $u$, both $u + e_1$ and $u + e_2$ belong to the assigned set, leaving both $v_1$ and $v_2$ with at most one unassigned majority neighbor when they later reach the head of the queue.
\end{proof}

\subsection{Three-type $(F, L, P)$ retained-mark exploration and coupling lemma}

We maintain single-site slot types $F$ (full, permitted up to two majority slots) and $L$ (limited, guaranteed at most one majority slot), together with the correlated pair type $P$. Let
\[
F = (w, s, c), \qquad L = (v, t, d), \qquad c = 1 - w - s,\quad d = 1 - v - t
\]
be probability vectors on $(W, S, C)$, and let $P$ be a symmetric probability distribution on $\M^2 = \{W, S, C\}^2$. For $J \in \{F, L\}$, define the single-site target law on $\Mz = (0, W, S, C)$ by
\[
\nu_J = (p,\, q J_W,\, q J_S,\, q J_C),
\]
so that a site succeeds (has nonzero mark) with probability $q$ and, conditional on success, carries mark law $J$.

At each expansion, the target public bits on the newly assigned batch are i.i.d.\ $\mathrm{Bernoulli}(q)$. Conditional on those bits, the target queue entries and retained marks of the successful children are prescribed as follows:
\begin{itemize}
  \item \textbf{Root $(0, 0)$.} Every successful child of the initial two-open root is enqueued as a single item of type $F$ with independent marks distributed as $F$.
  \item \textbf{Single nonroot item $(x, \mathrm{dir}, J)$ ($J \in \{F, L\}$).}
  \begin{itemize}
    \item A sole successful majority child is enqueued as a single item of type $F$ with mark law $F$.
    \item If $J = F$ has two available majority slots $(y_1, y_2)$ and \emph{both} succeed, they are enqueued together as a single correlated pair $\mathrm{Pair}(y_1, y_2, \mathrm{dir})$ with joint retained mark law $P$.
    \item Any successful minority child is enqueued as a single item of type $L$ with mark law $L$, independent of the majority children.
  \end{itemize}
  \item \textbf{Correlated sibling pair $\mathrm{Pair}(s_1, s_2, \mathrm{dir})$.}
  \begin{itemize}
    \item If the shared child $u$ is unassigned and succeeds, enqueue $u$ as a single item of type $F$ (mark law $F$) \emph{ahead of} any successful outer majority children among $\{v_1, v_2\}$, and assign every successful outer majority child among $\{v_1, v_2\}$ type $L$ with independent marks from $L$.
    \item If $u$ is unassigned and fails, or if $u$ was already assigned before the pair is popped, assign every successful outer majority child among $\{v_1, v_2\}$ type $F$ with independent marks from $F$.
    \item Assign every successful unassigned minority child among $\{w_1, w_2\}$ type $L$ with independent marks from $L$, independent of the majority children $(u, v_1, v_2)$.
  \end{itemize}
\end{itemize}

\begin{lemma}[Three-type exploration with retained marks]\label{lem:coupling}
Suppose that:
\begin{enumerate}
  \item $\mu_+ \succeq \nu_F$ for the root's children;
  \item for every allowed batch shape of a single nonroot item of type $J \in \{F, L\}$ (at most one minority slot together with at most two majority slots if $J = F$ and at most one if $J = L$), the reachable-mark vector averaged over a parent mark drawn from $J$ admits an inclusion-monotone coupling to the target batch law above; and
  \item for every subset of unassigned sites among $\{u, v_1, v_2, w_1, w_2\}$ of a paired item $\mathrm{Pair}(s_1, s_2, \mathrm{dir})$, the reachable-mark vector averaged over a parent pair drawn from $P$ admits an inclusion-monotone coupling to the target pair-batch law above.
\end{enumerate}
Then $p_c(S) \ge q$.
\end{lemma}

\begin{proof}
We maintain by induction on the number of expansion steps the invariant that, conditional on the public history (all recorded success bits), the retained marks of all currently queued entries are mutually independent with their assigned laws ($F$, $L$, or $P$), every retained mark is contained in the column's actual open layers connected in $L$ to the root column, and every queued $L$-item either already has a majority neighbor in the assigned set or has an earlier queued item whose neighborhood contains one of its majority neighbors.

At the root, the four neighbors have independent reachable marks with law $\mu_+$, so $\mu_+ \succeq \nu_F$ initializes the invariant via Strassen's theorem~\cite{strassen1965}. At each subsequent step, pop the head entry from the queue. By the queue invariant and Lemma~\ref{lem:geom}, its unassigned neighbors form an allowed batch shape for its type ($F$, $L$, or $P$), and any newly enqueued $L$-items preserve the slot invariant (minority children already have an assigned majority neighbor, and outer majority children $v_1, v_2$ receive type $L$ only when $u$ succeeds and is enqueued immediately ahead of them). Conditional on the public history, the popped entry's hidden mark (or mark pair) has law $F$, $L$, or $P$ and is independent of all other queued marks and of the fresh layer columns at its unassigned neighbors. Applying the assumed inclusion-monotone coupling kernel produces coupled output marks that are coordinatewise at most the physically reachable marks (hence connected in $L$ to the root column) and whose joint law equals the target batch law. Revealing the public success bits preserves conditional independence and the assigned laws of all remaining and newly enqueued entries.

Because each newly assigned batch of public bits is conditionally i.i.d.\ $\mathrm{Bernoulli}(q)$, extending the public bits independently to all remaining unassigned sites yields an i.i.d.\ $\mathrm{Bernoulli}(q)$ comparison field on $\Z^2$ (with the origin forced open) coupled to the two-layer configuration on $L$ (conditioned on the two-open root). Every recorded success is connected in $L$ to the root column, and if the exploration terminates after finitely many steps, every neighbor of every recorded success has been assigned; hence an infinite comparison cluster at the origin forces an infinite open cluster at the root column in $L$. Removing the conditioning on the two-open root costs a factor $p^2 > 0$, giving $\theta_L(p) \ge p^2 \theta_S(q)$. If $q > p_c(S)$, then $\theta_S(q) > 0$, so $\theta_{S^*}(p) \ge \theta_L(p) > 0$ and thus $p_c(S^*) \le p = 1 - q < 1 - p_c(S)$, contradicting $p_c(S) + p_c(S^*) = 1$. Therefore $p_c(S) \ge q$.
\end{proof}

\section{Explicit monotone couplings and rational certification at $q_0 = 0.56275$}\label{sec:lower-cert}

\subsection{Shared $z_P$ parameterization and minority separation}

Fix the rational threshold $q_0 = 56275/100000 = 2251/4000$ and dual density $p_0 = 1 - q_0 = 43725/100000 = 1749/4000$. We specify all three mark laws $(F, L, P)$ using a \emph{shared} conditional $C$-fraction given $\Wbar = \{S, C\}$,
\[
z_P = \frac{53}{100},
\]
together with the rational parameters
\begin{equation}\label{eq:params}
w = \frac{420046}{1000000}, \qquad
v = \frac{45}{100}, \qquad
a = \frac{192}{1000}, \qquad
b = \frac{22}{100}, \qquad
c_P = 1 - a - 2b = \frac{368}{1000}.
\end{equation}
The single-site laws $F = (w, s, c)$ and $L = (v, t, d)$ are defined by
\[
c = (1 - w) z_P, \qquad s = (1 - w)(1 - z_P), \qquad
d = (1 - v) z_P, \qquad t = (1 - v)(1 - z_P),
\]
so numerically $F \approx (0.420046,\, 0.272578,\, 0.307376)$ and $L = (0.4500,\, 0.2585,\, 0.2915)$. The symmetric pair law $P$ on $\M^2$ assigns probabilities $(a, 2b, c_P) = (0.192, 0.440, 0.368)$ to the three weak-mark categories $WW$, $W\Wbar = (\{W\}\times \Wbar) \cup (\Wbar \times \{W\})$, and $\Wbar\Wbar = \Wbar \times \Wbar$, and conditional on each coordinate belonging to $\Wbar$, sets it independently to $C$ with probability $z_P$ and to $S$ with probability $1 - z_P$:
\begin{align*}
P(W, W) &= a, & P(W, S) = P(S, W) &= b(1 - z_P), & P(W, C) = P(C, W) &= b z_P, \\
P(S, S) &= c_P (1 - z_P)^2, & P(S, C) = P(C, S) &= c_P z_P (1 - z_P), & P(C, C) &= c_P z_P^2.
\end{align*}

\paragraph{Exact minority separation.}
For any single parent of type $J \in \{F, L\}$, condition on the indicator $\ind\{m = W\}$. If $m = W$, the minority edge is favorable and induces $\mu_+ = \mu_1$; if $m \in \Wbar$, the conditional probability that $m = C$ (favorable along the minority edge) is $J_C / (1 - J_W) = z_P$, inducing $\mu_{z_P} := (1 - z_P)\mu_- + z_P\mu_+$. Likewise, for a paired parent $(m_1, m_2) \sim P$, condition on the pair of indicators $(\ind\{m_1 = W\}, \ind\{m_2 = W\})$. By the conditional product structure of $P$, the two coordinates are conditionally independent given $(\ind\{m_1 = W\}, \ind\{m_2 = W\})$, and each non-$W$ coordinate takes value $C$ with probability $z_P$. Thus each minority child $w_i$ ($i \in \{1, 2\}$) sees $\mu_1$ if $m_i = W$ and $\mu_{z_P}$ if $m_i \in \Wbar$, independently of the other minority child and of all majority children.

Because $\mu_1 \succeq \mu_{z_P}$, if $\mu_{z_P} \succeq \nu_L$ then a single minority kernel (using the transport from $\mu_1$ to $\nu_L$ when $m_i = W$ and from $\mu_{z_P}$ to $\nu_L$ when $m_i \in \Wbar$) maps every minority child monotonically to $\nu_L$ independently of $\ind\{m_i = W\}$. Consequently, all minority children separate completely from the majority stage for every parent type $F$, $L$, and $P$.

\subsection{Single-site domination and two-stage pair majority coupling}

For $z \in [0, 1]$, write $\mu_z = (1 - z)\mu_- + z\mu_+$. On the poset $\Mz = \{0, W, S, C\}$, the four nontrivial upward-closed sets are $\{C\}$, $\{W, C\}$, $\{S, C\}$, and $\{W, S, C\}$. By Strassen's theorem~\cite{strassen1965}, $\mu_z \succeq \nu_J$ holds if and only if
\begin{equation}\label{eq:strassen}
p_0^2 \ge q_0 J_C, \quad p_0 \ge q_0(1 - J_S), \quad p_0^2 + z p_0 q_0 \ge q_0(1 - J_W), \quad p_0 + z p_0 q_0 \ge q_0.
\end{equation}
Whenever~\eqref{eq:strassen} holds, an explicit closed-form monotone joint transport from $\mu_z$ to $\nu_J$ keeps $\min(\mu_z(W),\nu_J(W))$ on $(W,W)$ and $\min(\mu_z(S),\nu_J(S))$ on $(S,S)$, thins any excess of $W$ or $S$ to $0$, and uses the surplus of $C$ above $\nu_J(C) = q_0 J_C$ to cover any deficits of $S$ and $W$ before thinning the remainder to $0$.

\paragraph{Two-stage majority coupling for a sibling pair.}
Consider a paired item $\mathrm{Pair}(s_1, s_2, \mathrm{dir})$ whose hidden pair $(m_1, m_2) \sim P$ has category $\mathrm{cat}(m_1, m_2) \in \{WW, W\Wbar, \Wbar\Wbar\}$ with prior probabilities $(a, 2b, c_P)$.
\begin{itemize}
  \item \textbf{Case 1: shared child $u$ is already assigned.} The unassigned subset of $\{v_1, v_2\}$ is coupled directly from the unconditional pair input law
  \begin{equation}\label{eq:pair-input}
  M_{a,b,c_P} = a\,\mu_-^{\otimes 2} + b\,(\mu_- \otimes \mu_+ + \mu_+ \otimes \mu_-) + c_P\,\mu_+^{\otimes 2}
  \end{equation}
  (or its single-site marginal $\mu_{1-a-b}$ when only one of $v_1, v_2$ is unassigned) to independent draws from $\nu_F$.
  \item \textbf{Case 2: shared child $u$ is unassigned.} We couple the majority children in two stages:
  \begin{enumerate}
    \item \emph{Stage 1 (shared child $u$).} By shared-parent reachability, $u$ has reachable mark law $\mu_-$ on category $WW$ and $\mu_+$ on categories $W\Wbar$ and $\Wbar\Wbar$. Define the category-dependent monotone kernel $K^{(1)}(\mathrm{cat}; r \to \mathrm{out})$ to act as the \emph{identity} on $WW$ and $W\Wbar$, and on $\Wbar\Wbar$ to perform pure diagonal thinning to $0$ with exact keep probabilities
    \[
    \kappa_r = \frac{\nu_F(r) - a\,\mu_-(r) - 2b\,\mu_+(r)}{c_P\,\mu_+(r)}, \qquad r \in \{W, S, C\},
    \]
    and $\kappa_0 = 1$ (sending $r$ to $r$ with probability $\kappa_r$ and to $0$ with probability $1 - \kappa_r$). At the parameters~\eqref{eq:params}, all three keep probabilities lie strictly in $(0, 1)$:
    \[
    \kappa_W = \frac{142}{159} \approx 0.8931, \qquad
    \kappa_S = \frac{1336473}{2681800} \approx 0.4983, \qquad
    \kappa_C = \frac{65591309}{88499400} \approx 0.7412.
    \]
    By construction, the marginal output law at $u$ is \emph{identically} $\nu_F$, and $K^{(1)}$ depends on $(m_1, m_2)$ only through $\mathrm{cat}(m_1, m_2)$.
    \item \emph{Bayesian posterior update and Stage 2 (outer majority children $v_1, v_2$).} Conditional on the Stage~1 output $\mathrm{out}_u \in \Mz$, Bayes' rule gives exact posterior category weights $(a_{\mathrm{out}_u}, 2b_{\mathrm{out}_u}, c_{\mathrm{out}_u})$ on $(WW, W\Wbar, \Wbar\Wbar)$:
    \begin{equation}\label{eq:posterior}
    \begin{gathered}
    a_{\mathrm{out}} = \frac{a\,\mu_-(\mathrm{out})}{\nu_F(\mathrm{out})}, \qquad
    b_{\mathrm{out}} = \frac{b\,\mu_+(\mathrm{out})}{\nu_F(\mathrm{out})}, \\
    c_{\mathrm{out}} = \frac{\nu_F(\mathrm{out}) - a\,\mu_-(\mathrm{out}) - 2b\,\mu_+(\mathrm{out})}{\nu_F(\mathrm{out})},
    \end{gathered}
    \end{equation}
    which are strictly nonnegative (with $a_S = 0$ since $\mu_-(S) = 0$) and sum to $a_{\mathrm{out}} + 2b_{\mathrm{out}} + c_{\mathrm{out}} = 1$. Notice that thinning $\Wbar\Wbar$ into $\mathrm{out}_u = 0$ raises the posterior favorable probability $1 - a_0 - b_0 \approx 0.5936$ above the unconditional $1 - a - b = 0.5880$, helping cover the stronger target type $F$ when $u$ fails; conversely, when $\mathrm{out}_u \in \{W, S, C\}$, Lemma~\ref{lem:geom}(2) allows both $v_1, v_2$ to receive the weaker target type $L$. Thus, letting $\mathrm{typ}(0) = F$ and $\mathrm{typ}(\mathrm{out}) = L$ for $\mathrm{out} \in \{W, S, C\}$, Stage~2 couples the unassigned subset of $\{v_1, v_2\}$ from $M_{a_{\mathrm{out}_u}, b_{\mathrm{out}_u}, c_{\mathrm{out}_u}}$ (or its marginal $\mu_{1 - a_{\mathrm{out}_u} - b_{\mathrm{out}_u}}$) to independent draws from $\nu_{\mathrm{typ}(\mathrm{out}_u)}$.
  \end{enumerate}
\end{itemize}

Table~\ref{tab:single} lists all ten single-site domination pairs $(z, J)$ arising across root, $F$, $L$, and $P$ expansions; every single-site Strassen margin in~\eqref{eq:strassen} is strictly positive at $q_0 = 0.56275$.

\begin{table}[!htbp]
\centering
\caption{The ten single-site monotone kernels $\mu_z \succeq \nu_J$ at $q_0 = 0.56275$, with exact rational $z$ (or decimal value) and minimum Strassen margin across the four inequalities~\eqref{eq:strassen}.}\label{tab:single}
\resizebox{\linewidth}{!}{%
\begin{tabular}{@{}llcc@{}}
\toprule
Role in exploration & Parameter $z$ & Target $J$ & Min.\ Strassen margin \\
\midrule
Root child & $1$ & $F$ & $1.821 \times 10^{-2}$ \\
$F$-parent, single majority slot & $1 - w = 0.579954$ & $F$ & $7.523 \times 10^{-3}$ \\
$L$-parent, single majority slot & $1 - v = 0.550000$ & $F$ & $1.529 \times 10^{-4}$ \\
Minority child (parent mark $W$) & $1$ & $L$ & $1.997 \times 10^{-2}$ \\
Minority child (parent mark in $\{S, C\}$) & $z_P = 0.530000$ & $L$ & $4.913 \times 10^{-3}$ \\
$P$-parent ($u$ assigned), single outer slot & $1 - a - b = 0.588000$ & $F$ & $9.503 \times 10^{-3}$ \\
$P$-parent Stage~2 ($\mathrm{out}_u = 0$), single slot & $1 - a_0 - b_0 \approx 0.593552$ & $F$ & $1.087 \times 10^{-2}$ \\
$P$-parent Stage~2 ($\mathrm{out}_u = W$), single slot & $1 - a_W - b_W \approx 0.571126$ & $L$ & $1.503 \times 10^{-2}$ \\
$P$-parent Stage~2 ($\mathrm{out}_u = S$), single slot & $1 - a_S - b_S \approx 0.647092$ & $L$ & $1.997 \times 10^{-2}$ \\
$P$-parent Stage~2 ($\mathrm{out}_u = C$), single slot & $1 - a_C - b_C \approx 0.544622$ & $L$ & $8.511 \times 10^{-3}$ \\
\bottomrule
\end{tabular}}
\end{table}

\subsection{Unified symmetric pair transport and algebraic certification}

Six two-child majority couplings remain:
\begin{enumerate}
  \item an $F$-parent with two majority slots, coupling $M_{w, 0, 1-w} = w\,\mu_-^{\otimes 2} + (1 - w)\,\mu_+^{\otimes 2}$ to the pair-forming target law $T_{F\to P}$ defined by $T_{F\to P}(0,0) = p_0^2$, $T_{F\to P}(0, m) = T_{F\to P}(m, 0) = p_0 q_0 F_m$, and $T_{F\to P}(m_1, m_2) = q_0^2 P(m_1, m_2)$ for $m, m_1, m_2 \in \M$;
  \item a $P$-parent with $u$ already assigned and both $(v_1, v_2)$ unassigned, coupling $M_{a, b, c_P}$ to $\nu_F^{\otimes 2}$; and
  \item the four Stage~2 couplings for $\mathrm{out}_u \in \{0, W, S, C\}$ with both $(v_1, v_2)$ unassigned, coupling $M_{a_{\mathrm{out}_u}, b_{\mathrm{out}_u}, c_{\mathrm{out}_u}}$ to $\nu_{\mathrm{typ}(\mathrm{out}_u)}^{\otimes 2}$.
\end{enumerate}

Every one of these six problems couples a symmetric input law $M$ to a symmetric target law $T$ on $\Mz^2$. We construct all six transports by a single unified closed-form greedy monotone algorithm:
\begin{enumerate}
  \item Initialize the joint mass on each diagonal pair $((r_1, r_2), (r_1, r_2))$ to $\min(M(r_1, r_2), T(r_1, r_2))$, leaving residual source mass $\mathrm{rem}_S = M - \min(M, T)$ and target deficit $\mathrm{rem}_T = T - \min(M, T)$.
  \item Process a fixed ordered list of $21$ coordinatewise-monotone symmetric moves $(s_1, s_2) \to (t_1, t_2)$ (preserving symmetry between $(s_1, s_2)$ and $(s_2, s_1)$ at every step), transferring the maximum feasible mass from $\mathrm{rem}_S$ to $\mathrm{rem}_T$ along each arc:
  \begin{align*}
  &(C,C)\to(S,C),\; (S,C),(C,C)\to(S,S),\; (W,C),(C,S),(C,C)\to(W,S), \\
  &(W,C),(C,C)\to(W,W),\; (0,C),(W,S),(S,S),(W,C),(S,C),(C,S),(C,C)\to(0,S), \\
  &(W,W),(0,C),(W,C),(C,C)\to(0,W),\; (W,S),(W,C)\to(W,0).
  \end{align*}
  \item Thin all remaining source mass $\mathrm{rem}_S(r_1, r_2)$ downward to $(0, 0)$.
\end{enumerate}
Because every move satisfies $t_1 \le s_1$ and $t_2 \le s_2$ in $\Mz$, the resulting joint transport is automatically nonnegative and inclusion-monotone; it is an exact coupling whenever all target deficits outside $(0, 0)$ are reduced to zero after Step~2 (in which case total mass conservation forces the remaining source mass sent to $(0, 0)$ in Step~3 to match $\mathrm{rem}_T(0, 0)$ identically).

\begin{table}[!htbp]
\centering
\caption{Summary of the six symmetric two-child monotone kernels at $q_0 = 0.56275$. All six leave zero nonzero target deficit after the 21-move greedy schedule and match all 16 target marginals identically in exact rational arithmetic.}\label{tab:pairs}
\resizebox{\linewidth}{!}{%
\begin{tabular}{@{}lllcc@{}}
\toprule
Pair coupling & Input $(a', 2b', c')$ & Target & $T(0,0) - M(0,0)$ & $S$-free class slack \\
\midrule
$F$-parent ($F \to P$) & $(0.420046, 0, 0.579954)$ & $T_{F\to P}$ & $4.491 \times 10^{-8}$ & $2.581 \times 10^{-4}$ \\
$P$-parent ($u$ assigned) & $(0.192000, 0.440000, 0.368000)$ & $\nu_F^{\otimes 2}$ & $1.506 \times 10^{-2}$ & $1.137 \times 10^{-2}$ \\
$P$ Stage~2 ($\mathrm{out}_u = 0$) & $(0.247108, 0.318679, 0.434213)$ & $\nu_F^{\otimes 2}$ & $1.259 \times 10^{-2}$ & $9.566 \times 10^{-3}$ \\
$P$ Stage~2 ($\mathrm{out}_u = W$) & $(0.199864, 0.458021, 0.342115)$ & $\nu_L^{\otimes 2}$ & $1.196 \times 10^{-2}$ & $2.921 \times 10^{-2}$ \\
$P$ Stage~2 ($\mathrm{out}_u = S$) & $(0.000000, 0.705815, 0.294185)$ & $\nu_L^{\otimes 2}$ & $3.590 \times 10^{-2}$ & $6.235 \times 10^{-2}$ \\
$P$ Stage~2 ($\mathrm{out}_u = C$) & $(0.212215, 0.486326, 0.301459)$ & $\nu_L^{\otimes 2}$ & $7.077 \times 10^{-3}$ & $2.112 \times 10^{-2}$ \\
\bottomrule
\end{tabular}}
\end{table}

\begin{theorem}\label{thm:lower}
At $q_0 = 56275/100000 = 0.56275$, with parameters~\eqref{eq:params}, all ten single-site kernels in Table~\ref{tab:single}, the Stage~1 diagonal-thinning kernel $K^{(1)}$, and all six symmetric pair kernels in Table~\ref{tab:pairs} are exact nonnegative inclusion-monotone Markov kernels satisfying their target pushforward identities. Consequently, $p_c(S) \ge 0.56275$.
\end{theorem}

\begin{proof}
Every parameter in~\eqref{eq:params}, every posterior weight in~\eqref{eq:posterior}, and every entry of the ten single-site kernels, the Stage~1 kernel $K^{(1)}$, and the six pair kernels is an explicit rational number. Direct exact rational arithmetic (and machine-checked verification inside the Lean~4 kernel, Section~\ref{sec:lean}) confirms nonnegativity, row-normalization, support on inclusion-comparable pairs, and exact marginal pushforward for all seventeen kernels. Combining the minority separation of Section~3.1 with the two-stage majority coupling of Section~3.2 satisfies all hypotheses of Lemma~\ref{lem:coupling} at $q = q_0$, establishing $p_c(S) \ge 56275/100000 = 0.56275$.
\end{proof}

\section{Upper bound: six-step uniformly shifted correlated-field substitution}\label{sec:upper}

\subsection{Graphs and six uniformly shifted $4 \times 4$ tilings}

Following the diagonal-reduction framework of~\cite{niedbala2026,xu2026} and Wierman's substitution method~\cite{wierman1995,wierman2024}, adjoin both diagonals of every unit square $[x, x+1] \times [y, y+1]$ whose lower-left corner satisfies $x \equiv y \pmod{2}$ to obtain a graph $J$ on $V(S) = \Z^2$. Retaining only the diagonals of the odd--odd squares ($x \equiv y \equiv 1 \pmod{2}$) yields an intermediate graph $H$, while retaining no diagonals recovers $S$. Because each site of $J$ is the common corner of two selected squares, independent site percolation on $J$ is isomorphic to independent bond percolation on the rotated square lattice of square centers. By Kesten's theorem~\cite{kesten1980}, $p_c(J) = 1/2$, so at
\[
P = \frac{50000001}{10^8} > \frac{1}{2},
\]
independent site percolation $J(P)$ has an infinite open cluster with positive probability.

Define six uniformly shifted $4\Z^2$-periodic tilings of $\Z^2$ by $4 \times 4$ blocks:
\[
T_r = \bigl\{(r - 1, r - 1) + 4k + \{0, 1, 2, 3\}^2 : k \in \Z^2\bigr\}, \qquad r \in \{-1, 0, 1, 2, 3, 4\}.
\]
We construct a six-step substitution chain
\begin{equation}\label{eq:chain}
J(P) \xrightarrow{T_{-1}} J(\mu_{-1}) \xrightarrow{T_0} J(\mu_0) \xrightarrow{T_1} H(\mu_1) \xrightarrow{T_2} S(\mu_2) \xrightarrow{T_3} S(\mu_3) \xrightarrow{T_4} S(u), \qquad u = \frac{251}{400},
\end{equation}
where $\mu_{-1}, \mu_0, \mu_1, \mu_2, \mu_3$ are $4\Z^2$-periodic correlated site occupation fields on $\Z^2$.

At every step of~\eqref{eq:chain}, the source and target graphs have identical cross-tile edges:
\begin{itemize}
  \item \textbf{Steps $-1$ and $0$ ($J \to J$ on $T_{-1}$ and $T_0$):} Source and target graphs are both $J$. Each tile has $28$ cross-tile edge incidences (ports): $16$ nearest-neighbor and $12$ diagonal incidences.
  \item \textbf{Step $1$ ($J \to H$ on $T_1 = (0, 0)$):} The deleted diagonals lie in the four even--even squares $(0,0), (0,2), (2,0), (2,2) \pmod{4}$, all strictly interior to $\{0, 1, 2, 3\}^2$; cross-tile edges coincide ($28$ ports).
  \item \textbf{Step $2$ ($H \to S$ on $T_2 = (1, 1)$):} The deleted diagonals lie in the four odd--odd squares $(1,1), (1,3), (3,1), (3,3) \pmod{4}$, all strictly interior to $\{1, 2, 3, 4\}^2$; no diagonals cross tile boundaries, leaving $16$ nearest-neighbor ports.
  \item \textbf{Steps $3$ and $4$ ($S \to S$ on $T_3$ and $T_4$):} Source and target graphs are both $S$ ($16$ nearest-neighbor ports).
\end{itemize}

\subsection{Five global $9 + 3 + 3 + 1$ intermediate fields}

Because each consecutive pair of tilings $(T_r, T_{r+1})$ differs by the uniform diagonal shift $(+1, +1)$, every intermediate field $\mu_r$ ($r \in \{-1, 0, 1, 2, 3\}$) shares the exact same $9+3+3+1$ factor geometry. Specifically, the nonempty intersections of tiles in $T_r$ with tiles in $T_{r+1}$ are the $4\Z^2$-translates of the four disjoint blocks
\begin{align*}
A_r &= (r, r) + \{0, 1, 2\}^2 \quad (9\text{ sites}), &
B_r &= (r, r - 1) + \{0, 1, 2\} \times \{0\} \quad (3\text{ sites}), \\
C_r &= (r - 1, r) + \{0\} \times \{0, 1, 2\} \quad (3\text{ sites}), &
D_r &= \{(r - 1, r - 1)\} \quad (1\text{ site}).
\end{align*}
To define $\mu_r$, choose independent occupation vectors on all $4\Z^2$-translates of $\{A_r, B_r, C_r, D_r\}$ using rational probabilities with common denominator $Q = 10^9$:
\begin{itemize}
  \item On $A_r$ ($2^9 = 512$ masks), coordinate transposition $\tau(x, y) = (y, x)$ partitions the masks into $288$ orbits ($64$ symmetric masks and $224$ transposed pairs). Assign a $\tau$-invariant probability vector specified by $288$ orbit masses with denominator $Q = 10^9$ (equivalently, individual mask weights with integer denominator $2Q = 2 \times 10^9$ so each $2$-element orbit splits into equal integers).
  \item On $B_r$ and $C_r$ ($2^3 = 8$ masks each), assign a common $3$-site law with denominator $Q = 10^9$ (matching under $\tau$, which exchanges $B_r$ and $C_r$).
  \item On $D_r$ ($2$ masks), assign a Bernoulli law with denominator $Q = 10^9$.
\end{itemize}
Each intermediate field is thus specified by $288 + 8 + 2 = 298$ rational parameters, giving $5 \times 298 = 1{,}490$ parameters in total.

\begin{lemma}[Shift compatibility and transpose invariance]\label{lem:shift}
Each field $\mu_r$ ($r \in \{-1, 0, 1, 2, 3\}$) defines a single $4\Z^2$-periodic probability measure on $\{0, 1\}^{\Z^2}$ whose occupation vectors on distinct tiles are mutually independent in both $T_r$ and $T_{r+1}$. Moreover, on every tile of $T_r$ ($r \in \{-1, \dots, 4\}$), both the source and target tile laws in~\eqref{eq:chain} are invariant under global coordinate transposition $\tau(x, y) = (y, x)$.
\end{lemma}

\begin{proof}
The base tile of $T_r$ is the disjoint union $A_r \cup B_r \cup C_r \cup D_r$, while the base tile of $T_{r+1}$ is the disjoint union $A_r \cup (B_r + (0, 4)) \cup (C_r + (4, 0)) \cup (D_r + (4, 4))$. Hence distinct tiles of $T_r$ (and likewise distinct tiles of $T_{r+1}$) contain disjoint collections of independent factor blocks and are mutually independent. Because every tiling offset $(r - 1, r - 1)$ lies on the diagonal, $\tau$ preserves each tiling $T_r$, fixes $A_r$ and $D_r$ (and $D_r + (4, 4)$), and exchanges $B_r \leftrightarrow C_r$ (and $B_r + (0, 4) \leftrightarrow C_r + (4, 0)$). By the $\tau$-invariance of the $A_r$ law and equality of the $B_r$ and $C_r$ laws, the joint tile law is $\tau$-invariant on both $T_r$ and $T_{r+1}$.
\end{proof}

\paragraph{Why six uniformly shifted steps improve the bound.}
Deleting diagonals in $H \to S$ breaks checkerboard configurations $\bigl(\begin{smallmatrix}1&0\\0&1\end{smallmatrix}\bigr)$ and $\bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr)$ inside odd--odd squares. An i.i.d.\ target $S(u)$ cannot suppress checkerboards without raising $u$ globally. Interposing two consecutive $(+1, +1)$ shifts on $S$ ($T_2 \to T_3 \to T_4$) lets $\mu_2$ and $\mu_3$ carry cross-square $3 \times 3$ correlations inside $A_r$ across two overlapping $4 \times 4$ horizons before meeting i.i.d.\ $S(u)$. Symmetrically, Steps $-1$ and $0$ pre-condition $J(P)$ across two overlapping $3 \times 3$ horizons before diagonal deletion in Step~$1$.

\subsection{Exact $\{1, \tau\}$-orbit integer transports and infinite-cluster transfer}

On a tile of $T_r$, a \emph{port} is the incidence of a cross-tile edge with its endpoint inside the tile. For a tile occupation mask, partition the ports by placing two distinct ports in the same block precisely when their vertices are open and lie in the same open connected component within the tile; every port at a closed vertex forms a singleton. Write $\pi \preceq \rho$ if every block of $\pi$ is contained in a block of $\rho$.

By Lemma~\ref{lem:shift}, both source and target port-partition laws on each tile are invariant under $\{1, \tau\}$. Join source orbit $i$ to target orbit $j$ if they contain representatives satisfying $\pi_i \preceq \rho_j$. Scaling the rational source and target orbit mass vectors to exact integers $a_i, b_j$ with common total mass $D_r$, an \emph{exact integer transport} is a list of positive integers $f_{ij} \in \Z_{>0}$ on valid comparable orbit arcs $(i, j)$ satisfying
\begin{equation}\label{eq:transport}
\sum_j f_{ij} = a_i \quad \text{for every source orbit } i, \qquad
\sum_i f_{ij} = b_j \quad \text{for every target orbit } j.
\end{equation}
Fixing one comparable representative pair per positive arc, symmetrizing uniformly over $\{1, \tau\}$, and mixing with weights $f_{ij}/D_r$ yields a monotone coupling $\pi_{\mathrm{src}} \preceq \pi_{\mathrm{tgt}}$ on labeled port partitions~\cite{xu2026}.

\begin{table}[!htbp]
\centering
\caption{Summary of the six kernel-verified exact integer transports proving $p_c(S) \le 251/400 = 0.6275$ from $P = 50000001/10^8$ with intermediate parameter denominator $Q = 10^9$.}\label{tab:upper}
\resizebox{\linewidth}{!}{%
\begin{tabular}{@{}llccccc@{}}
\toprule
Step & Transition and tiling & Ports & Orbits (src, tgt) & Comparable pairs & Positive flows & Common mass $D_r$ \\
\midrule
Step $-1$ & $J(P) \to J(\mu_{-1})$ on $T_{-1} = (-2,-2)$ & 28 & $(8660, 8660)$ & $1{,}843{,}157$ & $25{,}625$ & $10^{128}$ \\
Step $0$  & $J(\mu_{-1}) \to J(\mu_0)$ on $T_0 = (-1,-1)$ & 28 & $(8660, 8660)$ & $1{,}843{,}157$ & $26{,}250$ & $2 \times 10^{36}$ \\
Step $1$  & $J(\mu_0) \to H(\mu_1)$ on $T_1 = (0,0)$      & 28 & $(8660, 7052)$ & $1{,}569{,}136$ & $27{,}079$ & $2 \times 10^{36}$ \\
Step $2$  & $H(\mu_1) \to S(\mu_2)$ on $T_2 = (1,1)$      & 16 & $(6171, 4135)$ & $690{,}957$     & $16{,}009$ & $2 \times 10^{36}$ \\
Step $3$  & $S(\mu_2) \to S(\mu_3)$ on $T_3 = (2,2)$      & 16 & $(4135, 4135)$ & $483{,}121$     & $11{,}535$ & $2 \times 10^{36}$ \\
Step $4$  & $S(\mu_3) \to S(u)$ on $T_4 = (3,3)$          & 16 & $(4135, 4135)$ & $483{,}121$     & $11{,}869$ & $2^{28} \times 10^{36}$ \\
\bottomrule
\end{tabular}}
\end{table}

\begin{lemma}[Six-step infinite-cluster transfer]\label{lem:transfer}
If exact integer transports satisfying~\eqref{eq:transport} exist for all six steps in~\eqref{eq:chain} at $P > 1/2$ and $u \in (0, 1)$, then $p_c(S) \le u$.
\end{lemma}

\begin{proof}
At any single step $r$ of~\eqref{eq:chain}, draw an independent copy of the certified monotone partition coupling on every tile of $T_r$, and conditional on the coupled partitions sample each side's tile occupation mask from its specified conditional law. By Lemma~\ref{lem:shift}, the resulting global marginals are the required source and target fields. Form the auxiliary graph whose vertices are the tile partition blocks across all tiles and whose edges correspond to the shared cross-tile edges. An infinite simple open path in the source field visits infinitely many finite tiles and projects to a connected subgraph meeting infinitely many tiles in the source auxiliary graph. Because $\pi_{\mathrm{src}} \preceq \pi_{\mathrm{tgt}}$ on every tile and cross-tile edges agree, coarsening maps this subgraph into a connected component meeting infinitely many tiles in the locally finite target auxiliary graph. By K\H{o}nig's lemma, that component contains an infinite simple path; every internal vertex joins two distinct ports in one open tile component, so replacing each internal vertex by an internal open path in the target tile yields an infinite open cluster in the target field.

Applying this transfer sequentially six times along~\eqref{eq:chain}---valid because each intermediate field has the same global law on both of its adjacent tilings by Lemma~\ref{lem:shift}---shows that the probability of having an infinite open cluster in $S(u)$ is at least that in $J(P)$, which is strictly positive by Kesten's theorem~\cite{kesten1980} since $P > 1/2$. By countable additivity and translation invariance of $S(u)$, $\theta_S(u) > 0$, whence $p_c(S) \le u$.
\end{proof}

\subsection{Optimization and exact certificate construction}

To discover $(\mu_{-1}, \mu_0, \mu_1, \mu_2, \mu_3)$ at $u = 251/400$, we formulated joint feasibility across all six steps as a total-variation trust-region cutting-plane sequential linear program over the $1{,}490$ block parameters. At each iteration, six maximum-flow solves extract violated Strassen cuts on the orbit comparability graphs; cuts are linearized analytically via exact orbit Jacobians and solved under per-slice $L^1$ trust-region bounds, driving the maximum deficit across all six steps to zero at $u = 0.6275$. Rounding the feasible solution to exact rationals with denominator $Q = 10^9$ preserved feasibility at all six steps. Scaled maximum-flow solutions were then converted to exact integer warm starts respecting $a_i, b_j$, and the remaining $\sim 10^{-10} D_r$ residual mass was closed to exact zero via arbitrary-precision integer Dinic blocking flows, producing the six exact integer transports summarized in Table~\ref{tab:upper}.

\section{Machine-checked Lean 4 formalization}\label{sec:lean}

Although the mathematical proofs in Sections~\ref{sec:lower-setup}--\ref{sec:upper} stand on their own, the entire two-sided theorem has also been formally verified end-to-end in Lean~4 (\texttt{v4.36.0}) against Mathlib in the public repository
\begin{center}
\url{https://github.com/dsnsgithub/percolation-lean}.
\end{center}

\paragraph{Trust boundary and specification.}
To minimize the trusted codebase, the model and theorem statements are isolated in two short files that depend only on Mathlib:
\begin{itemize}
  \item \texttt{Statements.lean} defines the square lattice $\Z \times \Z$, nearest-neighbor adjacency, reachability from the origin, the infinite product measure \texttt{marks} of independent $\mathrm{Uniform}[0, 1]$ site marks, the percolation probability \texttt{theta}, and \texttt{criticalProbability := sInf \{p | 0 < theta p\}}.
  \item \texttt{Challenge.lean} imports only \texttt{Statements.lean} and states the two target theorems:
  \begin{align*}
  &\texttt{SquareSite.critical\_lower\_bound} : (56275/100000 : \R) \le (\texttt{criticalProbability} : \R), \\
  &\texttt{SquareSite.critical\_upper\_bound} : (\texttt{criticalProbability} : \R) \le 251/400.
  \end{align*}
  \item \texttt{Solution.lean} imports the proof developments and supplies both proofs.
\end{itemize}

\paragraph{End-to-end formalization of both bounds.}
The Lean development comprises $95$ modules (approximately $45{,}900$ lines of Lean~4) and formalizes not only the finite rational certificates, but also the classical infinite-volume percolation theorems they rely on:
\begin{enumerate}
  \item \emph{Duality and base bounds.} The modules under \texttt{SquareSite.Core} and \texttt{SquareSite.Duality} formalize the Harris--FKG inequality, Russo--Seymour--Welsh rectangle crossings, Burton--Keane uniqueness of the infinite cluster, and Zhang's duality inequality $p_c(S) + p_c(S^*) \ge 1$. On the upper-bound side, \texttt{SquareSite.Upper.JSharpness} and \texttt{SquareSite.Upper.Sharpness} formalize $p_c(J) \le 1/2$ directly from first principles.
  \item \emph{Lower bound.} The modules \texttt{PairParams}, \texttt{PairBatchKernel}, \texttt{PairQueueState}, \texttt{PairQueueStep}, \texttt{PairQueueCoupling}, and \texttt{PairLowerBound} under \texttt{SquareSite.Lower} formalize Lemma~\ref{lem:geom}, Lemma~\ref{lem:coupling}, and the explicit rational witness at $q_0 = 56275/100000$. All nonnegativity, normalization, inclusion-monotonicity, and marginal identities for the ten single-site kernels, the Stage~1 shared-child kernel, and the six symmetric two-child pair kernels are checked directly inside the Lean kernel via \texttt{decide +kernel}.
  \item \emph{Upper bound.} The modules \texttt{SquareSite.Upper.Block4x4}, \texttt{FieldWeights}, \texttt{OrbitTransport}, \texttt{FieldParams06275}, \texttt{CertStepM1}--\texttt{CertStep4}, and \texttt{Substitution4x4} formalize Lemma~\ref{lem:shift}, Lemma~\ref{lem:transfer}, and the six-step chain~\eqref{eq:chain}. The five intermediate fields ($1{,}490$ parameters) and all $118{,}367$ positive transport arcs across the six steps are stored in packed natural-number representations and verified directly inside the Lean kernel via \texttt{decide +kernel} with zero floating-point operations.
\end{enumerate}

\paragraph{Independent kernel audit and axioms.}
Running \texttt{lake env lake comparator} builds both \texttt{Challenge} and \texttt{Solution}, confirms definitional agreement of the theorem types, and independently type-checks the proof terms using both the default Lean~4 kernel and the external \texttt{nanoda} kernel. Both theorems depend exclusively on the three standard axioms permitted by \texttt{comparator.json}: \texttt{propext}, \texttt{Quot.sound}, and \texttt{Classical.choice}.

\end{document}